\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\mathscr}[1]{\mathfrak{#1}}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\markbox}[1]{\par\smallskip\noindent#1\par\smallskip}
\hypersetup{pdftitle={Supercongruences for companion solutions of third-order equations},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Third-order companion solutions]{Supercongruences for companion solutions of third-order equations}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
We compute the first correction term for the second solutions of all six Almkvist--Zudilin recurrences and two of Cooper's recurrences. For the first six, we compare primitives of two Eisenstein series in the same modular coordinate. For the two cases of Cooper, we use a binomial deformation and a rational sum over two arithmetic progressions, respectively. For $s_{18}$ we determine the first two digits and reduce the third to a boundary congruence, proved in a companion paper using seven blocks. Taking Hadamard products with the generating function of the central binomial coefficients transfers the results to nine fourth-order operators. A determinant identity reduces the computation of boundary values for all three of Cooper's companion sequences to indices near $p/3$ or $p/4$.
\end{abstract}
\maketitle
\section{Notation and main theorem}
Let $U_0=1,U_1=b$ and $W_0=0,W_1=1$. For $n\ge1$ both sequences satisfy
\[
 (n+1)^3Y_{n+1}=(2n+1)(an(n+1)+b)Y_n-n(cn^2+d)Y_{n-1}. \tag{1}
\]
We call $W$ the companion sequence. The order three refers to the differential equation. With the conventions of \cite{str,pm}, these nine rows complement the six of order two. For a prime $p\ge5$ we use $\chi_3=(\frac{-3}p)$, $\chi_5=(\frac5p)$ and the following sums in $\Fp$
\[
 T=\sum_{j\le p/2}j^{-3},\qquad
 J=\sum_{p/5<j\le 2p/5}j^{-3},\qquad S=\sum_{j\le p/3}j^{-2}.
\]
The summation indices are positive integers.
\begin{thm}\label{principal}
For the first eight rows the following congruence holds for $p\ge5$, with the sole exceptions $(p,\text{row})=(5,\eta),(5,s_{10}),(7,s_7)$.
\[
 \boxed{\lambda p^u W_p\equiv 1+p^v e\pmod{p^{v+1}}.} \tag{2}
\]
\end{thm}
\begin{center}
\begin{tabular}{llllll}\toprule
Row & $(a,b,c,d)$ & $\lambda$ & $u$ & $v$ & $e$\\\midrule
$\alpha$ & $(10,4,64,0)$ & $1$&3&3&$-T/12$\\
$\gamma$ & $(17,5,1,0)$ & $1$&3&3&$T/3$\\
$\delta$ & $(7,3,81,0)$ & $1$&3&3&$-T/27$\\
$\epsilon$ & $(12,4,16,0)$ & $1$&3&3&$T/8$\\
$\zeta$ & $(9,3,-27,0)$ & $\chi_3$&3&3&$2T/9$\\
$\eta$ & $(11,5,125,0)$ & $\chi_5$&3&3&$J/25$\\
$s_7$ & $(13,4,-27,3)$ & $1$&2&3&$5T/14$\\
$s_{10}$ & $(6,2,-64,4)$ & $1$&2&3&$T/5$\\\midrule
$s_{18}$ (\cite{PG14}) & $(14,6,192,-12)$ & $\chi_3$&2&2&$2S/3$\\\bottomrule
\end{tabular}
\end{center}
We include the last row to compare normalizations. Its third digit is proved in \cite{PG14} by an argument independent of the reduction in \S\S{}15--16. The proofs for the first eight rows and the boundary results do not assume this third digit.

\section{An inhomogeneous equation and two forms of weight four}
Put $\theta=t\,d/dt$, $\delta_q=q\,d/dq$, $D=1-2at+ct^2$ and
\[
 \mathcal L=\theta^3-t(2\theta+1)(a\theta^2+a\theta+b)
       +t^2(\theta+1)\big(c(\theta+1)^2+d\big).
\]
If $\Theta=\sum U_nt^n$ and $w=\sum W_nt^n$, then $\mathcal L\Theta=0$ and $\mathcal L w=t$. The monic operator obtained by dividing by $D$ is the symmetric square of the equation
\[
 D\theta^2 y+\tfrac12(\theta D)\theta y+
 \tfrac14\big((c+d)t^2-2bt\big)y=0 . \tag{3}
\]
Indeed, for $\theta^2+P\theta+Q$ the symmetric square has coefficients $3P,\ \theta P+2P^2+4Q,\ 2\theta Q+4PQ$. By uniqueness of the regular expansion at zero, $\Theta=y^2$ if $y(0)=1$.

Through \S{}6 we treat the six rows with $d=0$. In $\alpha,\delta,\eta$ we change $a,b$ to $-a,-b$, as in the modular parametrizations of \cite[\S\S{}9.5--9.10]{beu}. This multiplies $U_n$ by $(-1)^n$ and $W_n$ by $(-1)^{n-1}$ for $n\ge1$, so $W_p$ is unchanged. In the calculations $b$ denotes the coefficient after the sign change.

Let $q=e^{2\pi i\tau}$ be the modular coordinate, with $t=q+O(q^2)$ and, by the Wronskian of (3), $\delta_q t=t\Theta\sqrt D$. Define
\[
 M=\Theta\,\delta_q\log t,\qquad g=tM=\Theta\,\delta_q t.
\]
We have $\mathcal L(\Theta h)=\delta_q^3 h/M$. Indeed, after the change of variable the conjugated operator annihilates $1,\log q,(\log q)^2$ and has leading coefficient $D\Theta(\Theta\sqrt D)^{-3}=1/M$. Thus
\[
 w=\Theta I_g,\qquad I_g=\sum_{j\ge1}\frac{g_j}{j^3}q^j,\qquad
 W_p=[q^p](q/t)^p M I_g,\quad g_j=[q^j]g. \tag{4}
\]
The last equality follows by changing variables in the residue. If $M_j=[q^j]M$, then since $(q/t)^p\equiv1\bmod(p,q^p)$ we obtain
\[
 p^3 W_p\equiv g_p+p^3\sum_{j=1}^{p-1}\frac{g_j M_{p-j}}{j^3}
 \pmod{p^4}. \tag{5}
\]
The Eichler integral contributes two terms. The coefficient $g_p$ determines the first digits. The additive convolution determines the remaining correction.

\section{Modular data and Eisenstein decomposition}
In the table, $[a_1,\ldots,a_s]$ stands for $\prod_{j\mid N}\eta(j\tau)^{a_j}$ with the exponents listed in increasing order of the divisors of $N$. The letter $\eta$ in this product denotes the Dedekind eta function. We use the modular curve for $\Gamma_0(N)$ with the indicated involution $W_l$, taking no additional involution when $l=1$.
\begin{center}
\begin{tabular}{lrrll}\toprule
 & $N$ & $l$ & $t$ & $\Theta$\\\midrule
$\alpha$&6&3&$[-6,6,-6,6]$&$[4,-2,4,-2]$\\
$\gamma$&6&6&$[12,-12,-12,12]$&$[-5,7,7,-5]$\\
$\delta$&6&2&$[-4,-4,4,4]$&$[3,3,-1,-1]$\\
$\epsilon$&8&8&$[8,-8,-8,8]$&$[-4,6,6,-4]$\\
$\zeta$&9&9&$[6,-12,6]$&$[-3,10,-3]$\\
$\eta$&5&1&$[-6,6]$&$[5,-1]$\\\bottomrule
\end{tabular}
\end{center}
These are the genus-zero coordinates and weight-two forms of \cite{beu}. On the curve before taking the quotient, $t$ has simple poles at precisely the cusps where $\Theta$ has simple zeros. This follows from the formula for the order of $[a_j]$ at a cusp of denominator $C\mid N$,
\[
 \frac{N}{24\gcd(C^2,N)}\sum_{j\mid N}a_j\,\frac{\gcd(C,j)^2}{j}.
\]
There are no other zeros of $\Theta$. In row $\eta$ its character is $\psi_5(n)=(\frac n5)$ and in the other rows it is trivial on $\Gamma_0(N)$. In particular $M,g$ are holomorphic. Indeed, the eta product has no zeros in the upper half-plane and the logarithmic derivative of $t$ is regular in every cusp coordinate. In $g$ the possible simple poles of $t$ are cancelled by $\Theta$.

Write $E_k(q)=-B_k/(2k)+\sum_{n\ge1}\sigma_{k-1}(n)q^n$ for even weights $k\ge4$. The vector $(v_j)$ represents $\sum_{j\mid N}v_j E_4(q^j)$. In this notation we obtain
\begin{center}
\begin{tabular}{lll}\toprule
 & $M$ & $g$\\\midrule
$\alpha$&$(2,-32,-18,288)$&$(1,-1,-9,9)$\\
$\gamma$&$(-7,4,-9,252)$&$(1,-28,63,-36)$\\
$\delta$&$(1,-4,-81,324)$&$(1,-4,-1,4)$\\
$\epsilon$&$(-4,4,-16,256)$&$(1,-21,84,-64)$\\
$\zeta$&$(-3,0,243)$&$E_4\otimes\psi_3$\\\bottomrule
\end{tabular}
\end{center}
Twisting by $\psi_3(n)=(\frac n3)$ multiplies the coefficients by $\psi_3(n)$ and kills the constant term. For $\eta$, the coefficients of $M$ are $\sum_{j\mid n}\psi_5(j)j^3$ with constant term one, and those of $g$ are $\sum_{j\mid n}\psi_5(n/j)j^3$ with constant term zero. To verify the identities, compare coefficients from the constant term through degree $4[\mathrm{SL}_2(\mathbb Z):\Gamma_0(N)]/12$. This vanishing bound is four at levels $6,8,9$ and two at level $5$. After factoring out the leading monomial, it suffices to truncate each eta product after the factors with $jn\le4$ in the variable $q$. The accompanying verification program also checks higher degrees.

\section{\texorpdfstring{Lifting the convolution to weight $p-3$}{Lifting the convolution to weight p-3}}
Assume $p\ge7$. For $F=M,g$, let $\mathcal E_F$ denote the form of weight $p-3$ obtained by the following rules.
\begin{itemize}
\item Replace $E_4(q^j)$ by $j^{-3}E_{p-3}(q^j)$. In the twist by $\psi_3$ keep the twist when changing the weight.
\item For row $\eta$, the positive-index coefficients of $\mathcal E_M,\mathcal E_g$ are respectively \[\sum_{j\mid n}\psi_5(n/j)j^{p-4}\quad\text{and}\quad\sum_{j\mid n}\psi_5(j)j^{p-4}.\] The constant terms are zero and $-B_{p-3,\psi_5}/(2(p-3))$.
\end{itemize}
The coefficients are $p$-integral. For the constant terms this follows from the formula for generalized Bernoulli numbers in terms of $B_{p-3}(a/5)$ and the $p$-integrality of $B_i$ for $0\le i\le p-3$. Let $\alpha_F$ denote the constant term of $\mathcal E_F$ and put $\lambda_M=1$, $\lambda_g=\lambda$ as in \S{}1. The divisor sums give, in characteristic $p$,
\[
 \delta_q^3\mathcal E_F=F-\lambda_F F^p. \tag{6}
\]
Indeed, for $p\nmid n$ the coefficient of $\mathcal E_F$ is $F_n/n^3$. For $p\mid n$ we have $F_n=\lambda_F F_{n/p}$ modulo $p$. The constant term of $g$ is zero and that of $M$ is one. Also
\[
 [q^p]\mathcal E_g\equiv(g_p-\lambda)/p^3\bmod p.
\]
The value is $1$ in the first four rows of the table in \S{}3, $\chi_3$ in $\zeta$ and $1$ in $\eta$.

\begin{lem}\label{racional}
There exist polynomials $H,P_M,P_g$ in $\Fp[t]$ of degrees at most $p-1,p-2,p-2$, respectively, such that
\[
 H=\Theta^{1-p},\qquad R_F:=\Theta\mathcal E_F=P_F/H
\]
as series at the cusp.
\end{lem}
\begin{proof}
Let $E^*$ be the level-one Eisenstein series of weight $p-1$ normalized to have constant term one. It satisfies $E^*\equiv1\bmod p$. On the modular curve for $\Gamma_0(N)$ consider the two functions of weight zero
\[
 H^*=\frac{(E^*)^2}{\Theta^{p-1}},\qquad
 P_F^*=\frac{\Theta\mathcal E_F E^*}{\Theta^{p-1}}.
\]
The characters cancel. The only possible poles lie over $t=\infty$ and have orders at most $p-1,p-2$. For $N=5$ these functions are already polynomials in $t$. In the other cases we average each function with its transform under $W_l$. This preserves the bounds and yields polynomials in the coordinate on the quotient. We now check that it also preserves the reduction of the series.

For a divisor $j$ of $N$, let $j'=jl/\gcd(j,l)^2$. Acting by $W_l$ on $E_k(q^j)$ gives $(j'/j)^{k/2}E_k(q^{j'})$ under the weight-$k$ slash operator normalized by the determinant. This follows by reducing the change-of-variable matrix by $\mathrm{SL}_2(\mathbb Z)$. If $\Theta|_2 W_l=\varepsilon\Theta$, invariance of $t$ implies that $M$ and $g$ have this same sign. On changing the weight and the factor $j^{-3}$, the ratio of the two transformation factors is
\[
 (j'/j)^{(p-1)/2}\equiv \left(\frac lp\right)\pmod p .
\]
Thus $\mathcal E_F|_{p-3} W_l\equiv\varepsilon(\frac lp)\mathcal E_F$. For the twist at level nine, $E_k\otimes\psi_3$ has sign $-1$ under $W_9$ for every even $k$. Indeed, it is the difference of the translates by $1/3$ and $-1/3$ divided by the Gauss sum. The inversion $\tau\mapsto-1/(9\tau)$ interchanges the two translates with a factor $(3\tau)^k$, which the slash operator removes. Also $(\frac9p)=1$.

Finally $E^*|_{p-1}W_l\equiv(\frac lp)$ by the level-one rule itself. Thus the averages reduce to the required expressions. The coefficients of the averaged polynomials are $p$-integral because both expansions are integral and $t=q+O(q^2)$ has an integral compositional inverse.
\end{proof}
\section{Cancellation of poles}
\begin{lem}\label{cancelacion}
With the preceding notation,
\[
 \lambda [t^p]R_g=\alpha_M\quad\text{in }\Fp.
\]
\end{lem}
\begin{proof}
The polynomial $H$ satisfies $\mathcal LH=0$ since $H=\Theta/\Theta^p$. Its degree is exactly $p-1$. If the degree were $j<p-1$, the leading coefficient of its image under $\mathcal L$ would contain the nonzero factor $c(j+1)^3$. Thus $R_F=O(1/t)$ at infinity. Since $\Theta=H\Theta^p$, we also have $[t^p]\Theta=b$ in $\Fp$.

The zeros of $H$ away from $tD=0$ have multiplicity at most two by the differential equation and the degree bound. Indeed, a zero of order $3\le j\le p-1$ would give a term of order $j-3$ in the third derivative with factor $j(j-1)(j-2)\ne0$, which cannot cancel. At the two simple zeros of $D$ any zero of $H$ is simple. To see this, use (3) in the form
\[
 2DH\theta^2H-D(\theta H)^2+(\theta D)H\theta H+
 (ct^2-2bt)H^2=0.
\]
We obtain the identity first for $\Theta=y^2$ and then for $H$ by multiplying by $\Theta^{-2p}$. At a root of $D$, if the order of $H$ is $j\ge1$, the leading coefficient has a factor $j(j-1)$, whence $j=1$. At $t=0$ we have $H(0)=1$.

Applying (6) and the conjugated equation of \S{}2 to $R_g$ and $R_M$, we obtain
\[
 \mathcal LR_g=t-\lambda t^p M^{p-1},\qquad
 \mathcal LR_M=1-M^{p-1}.
\]
Since $t^p$ is constant under differentiation, the combination
\[
 \boxed{Q=\lambda R_g-t^pR_M,\qquad\mathcal LQ=\lambda t-t^p} \tag{7}
\]
has polynomial image. If it had a pole of order one or two at an ordinary point, the third derivative would produce a pole of order four or five. At a root of $D$ only a simple pole would be possible. The indicial polynomial there is proportional to $\rho(\rho-1)(\rho-1/2)$, which is nonzero at $-1$ for $p\ge7$. Hence $Q$ is a polynomial. By the behaviour of both functions at infinity its degree is at most $p-1$. Thus $0=[t^p]Q=\lambda[t^p]R_g-R_M(0)$ and $R_M(0)=\alpha_M$.
\end{proof}

\section{Computing the six corrections}
When extracting $[t^p]$ from $w=\Theta I_g$, the only nonintegral term of $I_g$ that can contribute is $g_p q^p/p^3$. Subtract $\lambda q^p/p^3$ from $I_g$ before reducing. By (6) and the calculation of $[q^p]\mathcal E_g$, the difference agrees through degree $p$ with $\mathcal E_g-\alpha_g$ modulo $p$. Since $[t^p](\Theta q^p)=1$, the term removed contributes exactly $\lambda/p^3$ to $W_p$. The preceding lemmas give
\[
 \boxed{\frac{\lambda p^3 W_p-1}{p^3}
 \equiv\lambda([t^p]R_g-b\alpha_g)
 =\alpha_M-\lambda b\alpha_g\pmod p.} \tag{8}
\]
This evaluates the convolution in (5) using just two constant terms. Put $B=B_{p-3}$ and $e_*=-B/(2(p-3))\equiv B/6$. Faulhaber's formula gives $T=-2B\bmod p$. The next table expresses the two constants as rational multiples of $e_*$, without dividing by a quantity that might vanish after reduction.
\begin{center}
\begin{tabular}{lrrr}\toprule
 & factor of $\alpha_M$ & factor of $\alpha_g$ & final factor of $e_*$\\\midrule
$\alpha$&$-4/3$&$7/12$&1\\
$\gamma$&$-17/3$&$-1/3$&$-4$\\
$\delta$&$-1$&$13/27$&$4/9$\\
$\epsilon$&$-13/4$&$-7/16$&$-3/2$\\
$\zeta$&$-8/3$&$0$&$-8/3$\\\bottomrule
\end{tabular}
\end{center}
For $\eta$ we have $\alpha_M=0$ and $\alpha_g=-5^{p-4}(B_{p-3}(1/5)-B_{p-3}(2/5))/(p-3)$. If $k=p-3$, Faulhaber's formula expresses $kJ$ as the difference of the values of $B_k$ at $1+\lfloor 2p/5\rfloor$ and $1+\lfloor p/5\rfloor$. Modulo $p$ the symmetry $B_k(x)=B_k(1-x)$ gives $\chi_5(B_k(2/5)-B_k(1/5))$. Combining this with $5^{p-1}\equiv1$ yields $5\chi_5\alpha_g=J/25\bmod p$. This completes the six rows for $p\ge7$. For $p=5$ the values of $p^3W_p\bmod625$ obtained from (1), in the order $\alpha,\gamma,\delta,\epsilon,\zeta$, are $126,126,126,126,124$. Row $\eta$ is excluded at this prime.

\section{Harmonic sums for Cooper's rows}
Let $H_n^{(r)}=\sum_{i=1}^n i^{-r}$, $H_n=H_n^{(1)}$, $h=(p-1)/2$ and $L=H_{p-1}^{(2)}$. We need
\[
 L\equiv-pT/3\bmod p^2,\quad H_{p-1}\equiv-pL/2\bmod p^3,\quad
 H_h^{(2)}\equiv-7pT/6\bmod p^2. \tag{9}
\]
For the first congruence, $i^{-2}\equiv 2i^{p-3}-i^{2p-4}\bmod p^2$ on the units. Faulhaber's formula gives $p(2B_{p-3}-B_{2p-4})$ modulo $p^2$, since the quadratic term has odd index and the higher terms can lose at most one factor of $p$. Kummer's congruence $B_{2p-4}/(2p-4)\equiv B_{p-3}/(p-3)$ gives the result. The second identity follows by pairing $i$ with $p-i$ and using $H_{p-1}^{(3)}\equiv0\bmod p$. The third follows from $L\equiv2H_h^{(2)}+2pT\bmod p^2$.

\begin{lem}\label{armonica}
We have $\sum_{j=1}^h(H_{2j}-H_j)/j^2\equiv-T\bmod p$.
\end{lem}
\begin{proof}
Separating even and odd indices and reflecting about the midpoint modulo $p$ gives $2H_{2j}\equiv H_j+H_{h-j}-H_h$. Moreover,
\[
 \sum_{j=1}^h\frac{H_{h-j}}{j^2}=
 \sum_{n=1}^h\left(\frac{2H_{n-1}}{n^2}+\frac{H_{n-1}^{(2)}}n\right)
\]
by grouping terms with $i+j=n$ and decomposing $1/(ij^2)$. Subtracting $\sum H_j/j^2$ leaves $H_h H_h^{(2)}-2H_h^{(3)}$. The reflection formula completes the proof.
\end{proof}

\section{\texorpdfstring{Cooper's $s_{10}$ by shifting the lower index}{Cooper's s10 by shifting the lower index}}
Define
\[
 B(n,k;X)=\frac{n!}{\prod_{i=1}^k(i+X)\prod_{i=1}^{n-k}(i-X)},
 \qquad S_n(X)=\sum_{k=0}^n B(n,k;X)^4.
\]
The central identity is
\[
 [X^2]S_n(X)=20W_n. \tag{10}
\]
We give a certificate that verifies this identity directly in the recurrence. The argument parallels the shift for the cubic Franel sum in \cite{PG10}. Fourth powers produce a solution of a third-order differential equation.

For $n\ge2$ and $y=k+X$, let $P_n(y)=\sum_{i=0}^5 b_i y^i$ with
\begin{align*}
 b_0&=n^3(35-135n+175n^2-75n^3),\\
 b_1&=n^2(-84+372n-544n^2+260n^3),\\
 b_2&=n(70-390n+678n^2-374n^3),\\
 b_3&=-20+180n-412n^2+276n^3,\\
 b_4&=-30+118n-104n^2,\qquad b_5=-12+16n.
\end{align*}
With $F(n,k)=B(n,k;X)^4$ and $G(k)=y^4P_n(y)F(n,k)/(n^4(n-1)^3)$, direct multiplication gives
\begin{align*}
 &n^3F(n,k)-(2n-1)(6n(n-1)+2)F(n-1,k)\\
 &\quad +(n-1)(4-64(n-1)^2)F(n-2,k)=G(k+1)-G(k).
\end{align*}
We use $B(n,k+1;X)/B(n,k;X)=(n-y)/(y+1)$ to extend the range of indices. On decreasing $n$ by one the ratio is $(n-y)/n$. At $k=0$ the factor $y^4$ gives $G(0)=O(X^4)$. The first step beyond the top row gives the factor $(n-y)^4=X^4$ and the subsequent ratios are regular. Thus $G(n+1)$ and the tails of the two lower rows are $O(X^4)$. Extracting $[X^2]$ gives (1) with initial data $0,20$, proving (10).

At $n=p$ the interior terms are multiples of $p^4$ in $\Zp[[X]]$ because the binomial coefficient is a multiple of $p$ and all the denominator factors in the deformation are units. At the two endpoints only the quadratic coefficients of $\prod_{j=1}^p(1\pm X/j)^{-4}$ are needed. Hence
\[
 20p^2W_p\equiv p^2\left(4H_p^{(2)}+16H_p^2\right)
 \equiv 20-12p^2 L \pmod{p^4}.
\]
The second equality uses (9). For $p\ne5$ we obtain
\[
 \boxed{p^2 W_p\equiv1+\tfrac15 p^3T\pmod{p^4}.}
\]
The appearance of $p^2$ in place of $p^3$ reflects the extraction of a second derivative, even though the period operator has order three.

\section{\texorpdfstring{Cooper's $s_7$ and the two progressions}{Cooper's s7 and the two progressions}}
The starting point is a rational function with double and simple poles. We compare the sum over positive integers with the sum over positive nonintegral half-integers. Their difference cancels a boundary term at infinity.

Let
\[
 R_n(t)=\frac{\prod_{j=1}^n(t-j)\prod_{j=0}^{n-1}(2t+j)}
 {\prod_{j=0}^n(t+j)^2}
 =\sum_{k=0}^n\left(\frac{A_k}{(t+k)^2}+\frac{B_k}{t+k}\right).
\]
The coefficients depend on $n$. Evaluating $(t+k)^2 R_n(t)$ and its derivative at $-k$ gives
\begin{align*}
 A_k&=\binom nk^2\binom{n+k}k\binom{2k}n,\\
 B_k&=A_k\big(3H_k-H_{n+k}-2H_{n-k}-2H_{2k}+2H_{2k-n}\big)
 &&(2k\ge n),\\
 B_k&=\frac{2(-1)^n(n+k)!(2k)!(n-2k-1)!}{k!^3(n-k)!^2}
 &&(2k<n).
\end{align*}
The decay at infinity gives $\sum B_k=0$. For $n\ge1$ put
\begin{align*}
 P_n(t)&=-14n^3+16n^2+18n+4+(-52n^2-18n+2)t-(30n+14)t^2,\\
 Q_n(t)&=(2t-1)P_n(t)/(2t+n-1).
\end{align*}
Clearing denominators verifies the identity
\begin{align*}
 &(n+1)^3R_{n+1}-(2n+1)(13n(n+1)+4)R_n+n(3-27n^2)R_{n-1}\\
 &\hspace{18mm}=Q_n(t+1)R_n(t+1)-Q_n(t)R_n(t),
\end{align*}
where the argument on the left is $t$. When we sum over $t=1/2,3/2,\ldots$ and subtract the sum over $t=1,2,\ldots$, the limits at infinity agree and the initial terms vanish. The difference satisfies the homogeneous recurrence. By partial fractions the difference is $2\zeta(2)\sum_k A_k-\sum_k D_k$ with
\[
 D_k=A_k(4H_{2k}^{(2)}-2H_k^{(2)})+2B_k(H_{2k}-H_k).
\]
This follows by separating the odd indices in the two harmonic sums. At $n=0,1$ the values of the difference are $2\zeta(2)$ and $8\zeta(2)-14$. By the irrationality of $\zeta(2)$ we obtain
\[
 \boxed{U_n=\sum_{k=0}^n A_k,\qquad 14W_n=\sum_{k=0}^n D_k.} \tag{11}
\]
Taking the difference of the two shifts is essential here. Each sum separately contains the nonzero limit of $Q_nR_n$.

\section{\texorpdfstring{The digit for $s_7$}{The digit for s7}}
Take $n=p$, $p\ne7$, and study (11) after multiplying by $p^2$. Index zero contributes nothing. At $1\le k\le h$ we have $A_k=0$ and $B_k/p\equiv-2/k^2\bmod p$ by Wilson's theorem applied to the factorials. Consequently
\[
 p^2D_k\equiv -4p^3(H_{2k}-H_k)/k^2\bmod p^4 .
\]
For $h<k<p$ put $D'_k=H_{2k-p}-H_k$. Then
\[
 A_k/p^2\equiv k^{-2}(1+p(2/k+D'_k))\bmod p^2,\qquad
 B_k/A_k=-3/p+2/k+O(p).
\]
The first equality uses $\binom pk=(-1)^{k-1}(p/k)\prod_{i<k}(1-p/i)$ and the expansions of $\binom{p+k}p$ and $\binom{2k}p$. For the second, separate the index $p$ in $H_{p+k}$ and $H_{2k}$ and use $H_{p-k}\equiv H_{k-1}\bmod p$. Substituting into $D_k$,
\[
 p^2D_k\equiv -2p^2/k^2-8p^3D'_k/k^2\bmod p^4.
\]
For $k=p-j$ we have $D'_{p-j}\equiv H_{2j}-H_j+1/(2j)$. Adding the two halves, Lemma \ref{armonica} gives
\[
 \sum_{k=1}^{p-1}p^2D_k
 \equiv-2p^2(L-H_h^{(2)})+8p^3T
 \equiv(19/3)p^3T\bmod p^4. \tag{12}
\]
At the endpoint, $A_p=\binom{2p}p^2\equiv4(1-2p^2 L)\bmod p^4$ by (9) and the product formula for $\binom{2p}p/2$. Also
\begin{align*}
 H_p&=p^{-1}-pL/2+O(p^3),& H_{2p}&=3/(2p)-2pL+O(p^3),\\
 H_p^{(2)}&=p^{-2}+L,& H_{2p}^{(2)}&=5/(4p^2)+2L+O(p^2).
\end{align*}
These follow by expanding the block $p+j$ for $1\le j<p$. Since $B_p/A_p=5H_p-3H_{2p}$, we obtain $p^2D_p\equiv14+4p^2L\equiv14-(4/3)p^3T\bmod p^4$. Together with (12) this proves
\[
 \boxed{p^2W_p\equiv1+\frac5{14}p^3T\bmod p^4.}
\]
This proves Theorem \ref{principal}.

\section{\texorpdfstring{$L$-values and the classification of the fifteen rows}{L-values and the classification of the fifteen rows}}
We use the Kubota--Leopoldt convention with the Euler factor at $p$ removed and Teichmüller character $\omega$. The three sums of \S{}1 satisfy the congruences
\begin{align*}
 T &\equiv -6L_p(3,\omega^{-2}),\\
 J/25 &\equiv (5\chi_5/2)\,L_p(3,\psi_5\omega^{-2}) &&(p\ne5),\\
 S &\equiv (9\chi_3/2)\,L_p(2,\psi_3\omega^{-1})
 \qquad\bmod p .
\end{align*}
For the first two we interpolate at $1-(p-3)$ and then evaluate at $3$. On a nontrivial branch the Iwasawa series is integral and its parameter $(1+p)^s-1$ belongs to $p\Zp$ for every $s\in\Zp$. Therefore its reduction is constant in $s$ even though the two arguments are incongruent modulo $p$ \cite{PG10,PG18}. The Euler factor at the interpolation point is one modulo $p$. With trivial character the value reduces to $B_{p-3}/3$. With the character of conductor five it reduces to $2\alpha_g$ in row $\eta$. For the third we use $1-(p-2)$ and the reflection formula for $B_{p-2}$, as in \cite{iwa}.

The following table summarizes the correction coefficients for the fifteen companion sequences. For the six of order two \cite{PG08} we use $W_0=0,W_1=1$ and
\[
 (n+1)^2W_{n+1}=(an(n+1)+b)W_n-cn^2W_{n-1}.
\]
Column $e$ follows the convention of (2), and $S_4=\sum_{j\le p/4}j^{-2}$. For F, changing the signs of $a,b$ simultaneously leaves $W_p$ unchanged.
\begin{center}
\begin{tabular}{lllll}\toprule
Rows & $u$ & $v$ & $e$ in the indicated order & Source\\\midrule
A, D &2&2&$0,\ 0$ & VIII\\
B, C, F &2&2&$S/3,\ S/3,\ 5S/6$ & VIII\\
E &2&2&$S_4/4$ & VIII\\
$\alpha,\gamma,\delta$ &3&3&$-T/12,\ T/3,\ -T/27$ & \S{}6\\
$\epsilon,\zeta,\eta$ &3&3&$T/8,\ 2T/9,\ J/25$ & \S{}6\\
$s_7,s_{10}$ &2&3&$5T/14,\ T/5$ & \S\S{}8--10\\
$s_{18}$ &2&2&$2S/3$ & \cite{PG14}\\\bottomrule
\end{tabular}
\end{center}
The signs in order two are $1$ for A and D, $\chi_3$ for B, C and F, and $(\frac{-1}p)$ for E. The branch of conductor four enters through $S_4\equiv8(\frac{-1}p)L_p(2,\chi_{-4}\omega^{-1})$. The table shows that the differential order determines neither the exponent $u$ that clears the denominator nor the character of the correction.

\section{From K3 surfaces to Calabi--Yau operators}
Let $C_n=\binom{2n}n$ and write $\star$ for the Hadamard product of series, which multiplies coefficients of the same index. For all nine rows, keeping the signs of the initial table, define
\[
 \widetilde U_n=C_n U_n,\qquad
 \widetilde W_n=\tfrac12 C_n W_n,\qquad
 \widetilde\Theta(t)=(1-4t)^{-1/2}\star\Theta(t).
\]
The factor $1/2$ fixes $\widetilde W_1=1$. Using $nC_n=2(2n-1)C_{n-1}$ in (1) gives the operator
\begin{align*}
 \mathcal L_4={}&\theta^4-2t(2\theta+1)^2(a\theta^2+a\theta+b)\\
 &+4t^2(2\theta+1)(2\theta+3)\big(c(\theta+1)^2+d\big).
\end{align*}
The period $\widetilde\Theta$ satisfies $\mathcal L_4\widetilde\Theta=0$ and the companion satisfies $\mathcal L_4\widetilde w=t$. The table gives the corresponding entries in the catalogue of operators of Calabi--Yau type \cite[\S{}3.1 and tables]{av}.
\begin{center}
\begin{tabular}{lrrrrrrrrr}\toprule
 & $\alpha$&$\gamma$&$\delta$&$\epsilon$&$\zeta$&$\eta$&$s_7$&$s_{10}$&$s_{18}$\\\midrule
AESZ &16&29&41&42&185&184&26&18&183\\\bottomrule
\end{tabular}
\end{center}
\begin{cor}
For the eight rows covered by the theorem of \S{}1 we have
\[
 \boxed{\lambda p^u\widetilde W_p\equiv
 1+p^3(e+T/3)\pmod{p^4}.}
\]
\end{cor}
\begin{proof}
By (9), $C_p/2=\prod_{j=1}^{p-1}(1+p/j)\equiv1-p^2L\equiv1+p^3T/3\bmod p^4$. Multiplying (2) by this factor gives the formula. For $s_{18}$ the third digit of \cite{PG14} remains unchanged modulo $p^3$.
\end{proof}

\textbf{Interpretation.} The symmetric square (3) and the Hadamard product are distinct operations. The former describes order three. The latter produces order four. For the six rows with $d=0$, the Clausen identities of \cite{avz} relate the squares of rows A, B, C, D, E, F to $\delta,\zeta,\alpha,\eta,\epsilon,\gamma$, respectively, after a change of argument and multiplication by an algebraic factor. Identifying an operator in a catalogue does not by itself construct a smooth projective model at every prime.

\section{Explicit integrals and the ninth row}
If $\Lambda$ is a Laurent polynomial with $\operatorname{CT}\Lambda^n=U_n$, then near $t=0$ we obtain
\[
 \Theta(t)=\int_{\mathbb T^3}\frac{d\mu}{1-t\Lambda},\qquad
 \widetilde\Theta(t)=\int_{\mathbb T^3}\frac{d\mu}{\sqrt{1-4t\Lambda}},
\]
where $\mu$ is normalized Haar measure. We may integrate the expansion term by term for $|4t|\max|\Lambda|<1$. The square root has value one at zero. Three examples with $\Lambda=P/(xyz)$ are
\begin{align*}
 P_\alpha&=(1+x+y+z)(xyz+xy+yz+zx),\\
 P_\gamma&=(y+z)(1+x)(1+x+y)(x+y+z),\\
 P_{s_{10}}&=(1+x)(1+y)(1+z)(1+xyz).
\end{align*}
The first gives the holomorphic Domb period that occurs in the equal-mass three-loop banana diagram after normalization of the kinematic parameter \cite{bkv}. The last gives the fourth power of a binomial coefficient in \S{}8. For the complete list see \cite{gor}. The full amplitude and the solutions of the inhomogeneous equations studied here require different boundary conditions \cite{PG15,PG16,PG17}.

\textbf{The ninth row.} The formula of \cite{PG14} for $s_{18}$ is
\[
 \chi_3p^2W_p\equiv1+\tfrac23p^2 S\pmod{p^3}.
\]
We now prove the first two digits directly and give an equivalent criterion for the third in terms of smaller indices.

\begin{thm}\label{parcial}
For $s_{18}$ and every $p\ge5$ we have
\[
 \boxed{\chi_3p^2W_p\equiv1\pmod{p^2}.}
\]
More precisely, $W_{p-1}\equiv0\bmod p$ and
\[
 U_{p-1}/p\equiv-3\chi_3\,3^{p-1}/(1-4p)\pmod{p^2}.
\]
\end{thm}
The proof uses the determinant of the two solutions and the following formula of Zudilin, recorded in \cite[Table 3]{gor}. Write $C_j=\binom{2j}j$ and
\begin{align*}
 U_n&=\sum_{k=0}^{\lfloor n/3\rfloor}(-1)^k\binom nk C_k C_{n-k} D(n,k),\\
 D(n,k)&=\binom{2n-3k-1}n+\binom{2n-3k}n\qquad(n\ge1).
\end{align*}

\section{\texorpdfstring{The first two digits of $s_{18}$}{The first two digits of s18}}
\begin{proof}[Proof of Theorem \ref{parcial}]
Let $m=\lfloor p/3\rfloor$, $\chi=\chi_3$. For $n=p-1$ and $0\le k\le m$ the product of factorials gives
\[
 \frac{(-1)^k}p\binom{p-1}k C_k C_{p-1-k}
 \equiv-\frac{1+p(2H_{2k+1}-3H_k)}{2k+1}\pmod{p^2}.
\]
Indeed, $(2p-2-2k)!/p$ equals $(p-1)!(p-2-2k)!$ times the factor $1+pH_{p-2-2k}$ modulo $p^2$. We use $H_{p-2-2k}\equiv H_{2k+1}\bmod p$ and expand the other quotients in powers of $p$.

At $k=m$ we have $D(p-1,m)=1+p(1-\chi)/2$. For $k<m$, using $\binom{p+j-1}{p-1}\equiv p/j\bmod p^2$ when $1\le j<p$, we obtain
\[
 D(p-1,k)\equiv-p\left(\frac1{3k+1}+\frac1{3k+2}\right)\pmod{p^2}.
\]
After division by $2k+1$ the sum in parentheses gives $3/(3k+1)-3/(3k+2)$. By reflection and $H_{p-1}\equiv0\bmod p$ we obtain
\[
\begin{array}{c|ccc}
 p&\sum_{k<m}(3k+1)^{-1}&\sum_{k<m}(3k+2)^{-1}&H_{2m+1}\\ \hline
 3m+1&-H_m/3&0&H_m+3\\
 3m+2&1&-H_m/3&H_m
\end{array}
\qquad\bmod p,
\]
where the sums start at zero. Adding the interior terms and the endpoint, with $2m+1=(2p+\chi)/3$, gives
\[
 U_{p-1}/p\equiv\chi\big(-3+p(2H_m-12)\big)\pmod{p^2}.
\]
For a primitive cube root of unity $z$, the binomial theorem gives
\[
 (1-z)^p+(1-z^2)^p\equiv3-pH_m\pmod{p^2}.
\]
The square of the left side is $3^{p+1}$ because $p\equiv\pm1\bmod6$ and $1-z=\sqrt3\exp(-i\pi/6)$ when $z=\exp(2\pi i/3)$. Hence $2pH_m\equiv-3(3^{p-1}-1)\bmod p^2$, as required.

\textbf{The other end of the recurrence.} Let $r<s$ be the two integers from 1 through $p-1$ satisfying $4r,4s\equiv\pm1\bmod p$. The coefficient $n(192n^2-12)$ in (1) vanishes at $r$ and $s$ modulo $p$. Thus the pairs $(U_j,W_j)$ for $r\le j\le p-1$ are proportional to the pair at $r$ modulo $p$.

To verify $U_r\ne0$ in $\Fp$ it suffices to show this at $s-1$. If $p=4r+1$, then $s-1=3r$ and only $k=r$ survives in Zudilin's formula. Indeed $C_{s-1-k}$ is a multiple of $p$ for all $k<r$. The last term has $D=1$ and all its other factors are units. If $p=4r-1$, then $s-1=3r-2$ and only $k=r-1$ survives, now with $D=3r$. In both cases $U_r$ is a unit. Thus $U_{p-1}\equiv0$ implies $W_{p-1}\equiv0\bmod p$.

\textbf{Determinant.} By (1), with $A_p=\prod_{j=1}^{p-1}(192-12/j^2)$,
\[
 p^3(W_pU_{p-1}-U_pW_{p-1})=A_p.
\]
The factors $4j-1,4j+1$ run through the odd integers between $3$ and $4p-3$. Hence
\[
 \frac{A_p}{p^2}=\frac{3^{p-1}}{4(4p-1)}\binom{4p}{2p}\binom{2p}p
 \equiv-\frac{3\cdot3^{p-1}}{1-4p}\pmod {p^3}.
\]
For the last congruence, separate the multiples of $p$ in the factorials. Each block of units has product $(p-1)!\bmod p^3$ by (9). Dividing the determinant by $p^2$ leaves
\[
 (p^2W_p)(U_{p-1}/p)= A_p/p^2+pU_pW_{p-1}.
\]
The final term belongs to $p^2\Zp$ and the factor $U_{p-1}/p$ is a unit. The preceding results allow us to divide and give the assertion.
\end{proof}

\section{An equivalent criterion for the third digit}
Define two integral quantities in $\Zp$
\[
 B_p^*=\frac{\chi_3 U_{p-1}/p-A_p/p^2}{p^2},\qquad
 C_p^*=\frac{W_{p-1}}p.
\]
By the binomial formula at $n=p$ we have $U_p\equiv6\bmod p$ because only $k=0$ contributes. The determinant gives the exact equivalence
\[
 \boxed{\chi_3p^2 W_p\equiv 1+\tfrac23 p^2 S\bmod p^3
 \quad\Longleftrightarrow\quad B_p^*-6C_p^*\equiv 2S\bmod p.}
\]
This equivalence separates an integer sum computable by Zudilin's formula from a term of the companion sequence. In Cooper's modular parametrization the pole of $t$ is an interior point and $g$ ceases to be holomorphic, preventing a direct application of \S\S{}3--5. The projection in \cite{PG14} gives separately $B_p^*\equiv-2S/3$ and $C_p^*\equiv-4S/9$, whose weighted difference is $2S$.

\section{A boundary relation common to all three of Cooper's rows}
For rows $s_7,s_{10},s_{18}$ take $m=3,4,4$, respectively. Thus $d=-c/m^2$. Here $\lambda=1,1,\chi_3$ in the same order. Let $r$ be the least positive integer satisfying $mr\equiv\pm1\bmod p$ and put $s=p-r$. Then $r$ is the integer nearest to $p/m$.
\begin{thm}\label{cooper}
For every prime $p\ge5$, the term $U_r$ is a unit, $p\mid W_{p-1}$ in $\Zp$ and
\[
 \boxed{\frac{U_{p-1}}p\equiv-(m-1)\lambda,\qquad
 \frac{W_{p-1}}p\equiv -m\lambda\,\frac{W_r}{U_r}\pmod p.}
\]
\end{thm}
\begin{proof}
On indices $0,\ldots,p-1$ use the tridiagonal matrix with diagonal entries $(2j+1)(aj(j+1)+b)$ and opposite off-diagonal entries $-j^3,-j(cj^2+d)$ between $j-1$ and $j$. Let $D_{hi}$ be the determinant on $[h,p-1-i]$ for $h,i=0,1$. The recurrence gives
\[
 D_{00}=p!^3U_p,\qquad D_{01}=(p-1)!^3 U_{p-1},\qquad D_{11}=(p-1)!^3 W_{p-1}.
\]
The first is a multiple of $p^3$ by the binomial formulas. In a tridiagonal determinant the selected edges occur as transpositions with weight $-j^4(cj^2+d)$. Modulo $p$ the two edges $r,s$ are cut. The middle block $[r,s-1]$ has determinant zero because its length is odd and reflection $j\mapsto p-1-j$ reverses the sign of each diagonal entry while preserving the edge products. Thus $D_{11}\equiv0$ and $W_{p-1}\equiv0\bmod p$.

As in \S{}14 the determinant of the solutions gives, now with $A_p=\prod_{j=1}^{p-1}(c+d/j^2)$,
\[
 (p^2W_p)(U_{p-1}/p)=A_p/p^2+pU_pW_{p-1},\qquad A_p/p^2\equiv-(m-1)\bmod p.
\]
Indeed, the two factors $mj\pm1$ divisible by $p$ give $p$ and $(m-1)p$. After removing them, the products of the two progressions reduce to $-1$ and $1$ by Wilson's theorem, and the remaining units in the product cancel. In every row $p^2W_p\equiv\lambda\bmod p$ by Theorems \ref{principal} and \ref{parcial}, with the two exceptional denominators covered by direct calculation ($p^3W_p=2880\bmod5^5$ for $s_{10}$ and $4466\bmod7^5$ for $s_7$). This gives the first formula and $D_{01}\equiv(m-1)\lambda p\bmod p^2$.

The identity for adjacent determinants, also obtained by expanding along the last row, is
\[
 D_{01}D_{10}-D_{00}D_{11}
 =\prod_{j=1}^{p-1}j^4(cj^2+d)=(p-1)!^6 A_p .
\]
Hence $D_{10}\equiv-\lambda p\bmod p^2$. Let $L_h$ and $R_i$ be the determinants on $[h,r-1]$ and $[s,p-1-i]$, with value one for an empty interval. We know $L_0\equiv(-1)^r R_0\bmod p$ by reflection. If both vanished modulo $p$, then on expanding $D_{01}$ and $D_{10}$ along the two special edges, the only contributions modulo $p^2$ would come from the term using edge $r$ in $D_{01}$ and the term using edge $s$ in $D_{10}$. Indeed, with neither edge there is a vanishing boundary factor and a vanishing central factor, while using both already contributes $p^2$. Using only the opposite edge leaves the vanishing boundary factor intact.

These two terms correspond under reflection. Removing the transposition leaves $p-3$ indices, an even number, so the remaining products agree modulo $p$. But the weights of edges $s$ and $r$, divided by $p$, are in the ratio $-(m-1)$ modulo $p$ since $mr=p\pm1$ and $ms=(m-1)p\mp1$. Thus $D_{10}/D_{01}\equiv-(m-1)$, contradicting $-1/(m-1)$ because $p\nmid m(m-2)$. Consequently $L_0=r!^3 U_r$ is a unit.

Put $x=L_1/L_0=W_r/U_r$ and $y=R_1/R_0\equiv-x\bmod p$. Expanding again along the two edges,
\[
 D_{11}-xD_{01}-yD_{10}+xyD_{00}\equiv0\pmod{p^2}.
\]
Every term without the left edge cancels by the ratio $x$, and every term without the right edge by $y$. Using both contributes $p^2$. Hence $D_{11}\equiv m\lambda p x\bmod p^2$. Wilson's theorem completes the proof.
\end{proof}
\markbox{\textbf{Consequence for the third digit.} For $s_{18}$, with $r$ the integer nearest to $p/4$, the criterion of \S{}15 takes the form
\[
 B_p^*+24\chi_3 W_r/U_r\equiv2S\pmod p .
\]
The companion term requires the recurrence only up to $r$ modulo $p$. The term $B_p^*$ depends solely on the integer sequence and the explicit product of \S{}14.}

\section{Checks, exceptions and scope}
The integer recurrence for $V_n=n!^3 W_n$ replaces $n(cn^2+d)$ in (1) by $n^4(cn^2+d)$ and clears the denominator. Thus one obtains $p^3W_p$ by dividing $V_p$ by $(p-1)!^3$. We retained five base-$p$ digits for the $22\,042$ primes between 5 and $250\,000$. A second CUDA kernel summed the three harmonic functions without using the recurrence values. Of $198\,378$ residues, $198\,375$ comparisons were valid and none showed a discrepancy. The three omissions $(p,\text{row},p^3 W_p\bmod p^5)$ are $(5,\eta,125)$, $(5,s_{10},2880)$ and $(7,s_7,4466)$.

\begin{center}
\begin{tabular}{ll}\toprule
Rows & Primes in the interval with $e=0$\\\midrule
$\alpha,\gamma,\delta,\epsilon,\zeta,s_{10}$ & $16843$\\
$\eta$ & $17,\ 73,\ 55829$\\
$s_7$ & $5,\ 16843$\\
$s_{18}$ & $205129$\\\bottomrule
\end{tabular}
\end{center}
The prime $5$ in $s_7$ comes from the numerator. In the other six rows governed by $T$, vanishing is equivalent to $p\mid B_{p-3}$ in the admissible range. Vanishing in $s_{18}$ agrees with that in rows B and C of \cite{PG08} and, apart from the factor $5$ at $p=5$, with that in F. These computations do not prove infinitude.

The program \texttt{validar.py} reproduces on the CPU $2745$ residues by modular division and $2715$ Hadamard tests, and evaluates (5) in $306$ cases. The identities of \S\S{}14--16 were checked for $305$ primes on the CPU. On the GPU, \texttt{bordes.py} verified the $66\,126$ cases of Theorem \ref{cooper} and the $22\,042$ cases of the criterion of \S{}16. The rational identities were checked through $n=25$. The accompanying files allow these checks to be repeated. The classification, holomorphic periods and parametrizations have independent precedents.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935057}{10.5281/zenodo.25935057}. The archive README lists the scripts and gives the commands for reproducing the checks.

\end{document}